\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ord}{\operatorname{ord}}
\begin{document}
\title[Wilson primes for an elliptic ring of class number one]{Wilson primes for an elliptic coordinate ring\\ of class number one}
\author{David Niedbala Giraudin}
\address{Independent researcher, France. ORCID 0009-0009-1526-1178}
\date{24 November 2026}
\begin{abstract}
Thakur characterised the Wilson primes of $\F_q[t]$ ($q$ odd) as the primes with vanishing second
derivative, and asked for generalisations to other function fields, for instance of class number one.
Let $A=\F_3[x,y]/(y^2-x^3+x+1)$, the coordinate ring of an elliptic curve with a single rational point; it is a
principal ideal domain. We define a Wilson product $W_d\in A$ which is the analogue of Thakur's $F_d$
and satisfies $W_d\equiv -1 \pmod \pi$ for every prime $\pi$ of degree $d$. We prove that $\pi$ is a Wilson
prime, i.e.\ $W_d\equiv-1\pmod{\pi^2}$, if and only if $D^2\pi=0$ and the coefficient of the monomial of degree
$d-1$ in $\pi$ vanishes, where $D$ is the invariant derivation. The second condition has no counterpart in
genus $0$; it is automatic for $d\equiv 2 \pmod 3$ and for $d=3$, and is a genuinely additional condition in degrees $6$ and $9$. There is no Wilson
prime of degree $d\equiv 1\pmod 3$, and $y^{4\cdot 25^k}+y^{25^k}-1$ $(k\ge 0)$ is an infinite family of Wilson
primes. The criterion is confirmed by exact computation on all $25\,430$ primes of degree at most $11$.
\end{abstract}
\maketitle

\section{Statement}
Let $k=\F_3$, $f=x^3-x-1$, and $A=k[x,y]/(y^2-f)$, the affine coordinate ring of the elliptic curve
$E\colon y^2=x^3-x-1$ with its point $\infty$ removed. Since $f$ takes the value $-1$ on $\F_3$, we have
$E(\F_3)=\{\infty\}$, hence the class number of $A$ is $\#E(\F_3)=1$: $A$ is a principal ideal domain with
$A^\times=k^\times$. Put $\deg=-\ord_\infty$, so $\deg x=2$, $\deg y=3$, and for a prime $\pi$,
$\deg\pi=\dim_k A/\pi$. The monomials $m_{2i}=x^i$, $m_{2i+3}=x^iy$ $(i\ge0)$ form a $k$-basis of $A$, with
exactly one monomial $m_j$ of each degree $j\ge 0$, $j\neq1$. For $a\in A$ we write $a=\sum_j a_jm_j$, with the convention $a_1=0$.

\begin{definition}\label{def}
For $d\ge2$ let $V_d$ be the $k$-span of the $m_j$ with $0\le j\le d+1$, $j\ne d$, and
\[ W_d=\prod_{v\in V_d\setminus\{0\}} v\ \in A. \]
\end{definition}
\begin{lemma}\label{lem:res}
For every prime $\pi$ of degree $d\ge2$, reduction $V_d\to A/\pi$ is bijective, and $W_d\equiv-1\pmod\pi$.
\end{lemma}
\begin{proof}
$\dim_kV_d=d$. A non-zero multiple $g\pi$ has degree $d+\deg g\in\{d\}\cup[d+2,\infty)$, and if it has degree $d$
it is $c\pi$, $c\in k^\times$, whose coefficient on $m_d$ is non-zero. So $V_d\cap\pi A=0$. The product of the
non-zero elements of a finite field is $-1$.
\end{proof}
In $\F_q[t]$ the analogous recipe (all monomials of degree $<d$) gives Thakur's $F_d$, the product of all non-zero
polynomials of degree less than $d$ \cite{T13,T24}; infinitely many Wilson primes in $\F_q[t]$ were exhibited for many $q$ in \cite{SSTT} and for every $q$ in \cite{T13}. The space $V_d$ is stable under the automorphisms
$(x,y)\mapsto(x+a,\pm y)$, $a\in\F_3$, of $A$.

\begin{definition} A prime $\pi$ of degree $d\ge 2$ is a \emph{Wilson prime} if $W_d\equiv-1\pmod{\pi^2}$.\end{definition}

Let $D$ be the $k$-derivation of $A$ with $Dx=-y$, $Dy=-1$ (it respects $y^2=f$ because $D(y^2)=-2y=y$ and
$D(f)=-Dx=y$). Since $2y\,dy=f'(x)\,dx=-dx$, we have $dx=y\,dy$, so $\Omega_{A/k}=A\,dy$ and $D=-d/dy$. For $\pi$
of degree $d$ put
\[ c(\pi)=\pi_{d-1}/\pi_d . \]
\begin{theorem}\label{thm:main}
Let $\pi$ be a prime of $A$ of degree $d\ge2$.
\begin{enumerate}
\item $\pi$ is a Wilson prime if and only if $\pi$ divides $D^2\pi+c(\pi)\,D\pi$.
\item $\pi$ is a Wilson prime if and only if $D^2\pi=0$ and $c(\pi)=0$.
\item There is no Wilson prime of degree $d\equiv1\pmod3$. If $d\equiv2\pmod3$, then $D^2\pi=0$ implies $c(\pi)=0$.
\end{enumerate}
\end{theorem}
In degree $3$ every prime is $\pm(y+\alpha x+\beta)$ and $D^2\pi=\alpha\pi_3=\pi_2$, so $D^2\pi=0$ again implies $c(\pi)=0$.
In degrees $6$ and $9$ the condition $c(\pi)=0$ is not a consequence of $D^2\pi=0$: in degree $6$ there are $12$
primes with $D^2\pi=0$, of which $6$ are Wilson primes; in degree $9$, $56$ and $14$. We do not know what happens
for general $d\equiv0\pmod3$.
\begin{theorem}\label{thm:inf}
Let $P\in\F_3[y]$ be monic irreducible with $P''=0$ and $\deg P\equiv1\pmod 3$. Then $P(y)$ is a Wilson prime of $A$ of
degree $3\deg P$. In particular $y^{4\cdot25^k}+y^{25^k}-1$ is a Wilson prime of degree $12\cdot 25^k$ for every $k\ge0$.
\end{theorem}

\section{Preliminaries}
\subsection*{Expansions at infinity} Let $u=x/y$, a uniformiser at $\infty$. From $y^2=f(x)$ one gets
$x=u^{-2}(1+O(u^4))$ and $y=u^{-3}(1+O(u^4))$, hence $m_j=u^{-j}(1+O(u^4))$ for all $j$. Consequently, for
$a\in A$ of degree $n$,
\begin{equation}\label{coef} a=\sum_{j=n-3}^{n}a_ju^{-j}+O(u^{-n+4}). \end{equation}
Moreover $dy=(1+O(u^2))\,du$ (the term $-3u^{-4}$ vanishes), so $dy$ has neither zero nor pole on $E$, and
\begin{equation}\label{Du} D(u^{-j})=j\,u^{-j-1}(1+O(u^2)). \end{equation}
\subsection*{The derivation} $D^3$ is a derivation (characteristic $3$) killing $x$ and $y$, so $D^3=0$. If
$Da=0$ then $da=0$, so $a$ is a cube in the fraction field, hence in $A$ ($A$ is normal): $\ker D=A^3$. If $\pi$ is
prime, its zeros on $E(\bar k)$ are simple and $dy$ does not vanish there, so $D\pi$ is a unit modulo $\pi$.

\section{Reduction to a linear coefficient}
Fix a prime $\pi$ of degree $d\ge2$, $\kappa=A/\pi$, and let $\rho\colon V_d\to\kappa$ be the bijection of
Lemma~\ref{lem:res}. Define the $k$-linear map $\partial\colon\kappa\to\kappa$ by $\partial(\rho(v))=D(v)\bmod\pi$.
Every $k$-linear endomorphism of $\kappa$ is uniquely $z\mapsto\sum_{j=0}^{d-1}\lambda_jz^{3^j}$,
$\lambda_j\in\kappa$; let $\lambda_0=\lambda_0(\pi)$ be the coefficient of $z$ for $\partial$.
\begin{proposition}\label{prop:lin}
$W_d\equiv-1+\pi\,\lambda_0/D\pi\pmod{\pi^2}$. In particular $\pi$ is Wilson if and only if $\lambda_0=0$.
\end{proposition}
\begin{proof}
The completion of $A$ at $\pi$ is $\kappa[[\pi]]$, with $\kappa$ embedded by Teichm\"uller representatives.
For $a\in A$ write $a\equiv\bar a+\delta(a)\pi\pmod{\pi^2}$ with $\bar a,\delta(a)\in\kappa$. Then $\delta$ is a
$k$-derivation $A\to\kappa$ with $\delta(\pi)=1$; as $\Omega_{A/k}=A\,dy$, $\delta=\overline{D(\cdot)}/\overline{D\pi}$.
Let $e(z)=\prod_{v\in V_d}(z-v)\in A[z]$. It is an additive polynomial, monic of degree $3^d$, and its coefficient
of $z$ is $\prod_{v\ne0}(-v)=W_d$. Modulo $\pi$ it is $z^{3^d}-z$, so
$e(z)\equiv z^{3^d}-z+\pi g(z)\pmod{\pi^2}$ with $g\in\kappa[z]$ additive of degree $<3^d$. For $v\in V_d$,
$v^{3^d}\equiv\bar v^{3^d}=\bar v\pmod{\pi^2}$, so $0=e(v)\equiv \bar v-v+\pi g(\bar v)$, i.e.\
$g(\bar v)=\delta(v)$. Hence $g(z)=\partial(z)/\overline{D\pi}$ for all $z\in\kappa$, and both sides being additive
polynomials of degree $<3^d$, they coincide. Comparing coefficients of $z$ gives the claim.
\end{proof}
\begin{lemma}\label{lem:trace}
For $a\in\kappa$ let $M_a$ be multiplication by $a$. Then $\tr_k(M_a\circ\partial)=\Tr_{\kappa/k}(a\lambda_0)$. Hence
$\lambda_0=0$ if and only if $\tr_k(M_a\circ\partial)=0$ for all $a\in\kappa$.
\end{lemma}
\begin{proof}
Let $\varphi$ be the Frobenius of $\kappa/k$. It suffices to show $\tr_k(M_b\varphi^j)=0$ for $0<j<d$. This trace is
$k$-linear in $b$, so equals $\Tr_{\kappa/k}(c_jb)$ for some $c_j$. Conjugating by $M_\zeta$,
$\zeta\in\kappa^\times$, gives $\Tr(c_jb)=\Tr(c_jb\,\zeta^{3^j-1})$ for all $b$, so $c_j(1-\zeta^{3^j-1})=0$; taking
$\zeta$ a generator of $\kappa^\times$ gives $c_j=0$.
\end{proof}

\section{The residue pairing and the kernel}
For $b,c\in A$ put $\langle b,c\rangle=-\Res_\infty\bigl(bc\,dy/\pi\bigr)$.
\begin{lemma}\label{lem:pair}
$\langle b,c\rangle=\Tr_{\kappa/k}\bigl(\bar b\bar c/\bar\pi_y\bigr)$ with $\pi_y=-D\pi$. So $\langle\ ,\ \rangle$ induces a
non-degenerate symmetric $k$-bilinear form on $\kappa$, and $\langle ab,c\rangle=\langle a,bc\rangle$.
\end{lemma}
\begin{proof}
The differential $bc\,dy/\pi$ has poles only at $\infty$ and at the zeros of $\pi$, which are simple and form one
Galois orbit. As $d\pi=\pi_y\,dy$, its residue at a zero $Q$ is $(bc/\pi_y)(Q)$. Apply the residue theorem.
\end{proof}
Write $a_1=a\otimes1$, $a_2=1\otimes a$ in $A\otimes_kA$, the coordinate ring of $(E\setminus\infty)^2$.
\begin{lemma}\label{lem:C}
Let $C=(y_1+y_2)/(x_1-x_2)$. Then
\begin{equation}\label{C} C=\frac{1}{y_2-y_1}-\frac{(x_2-x_1)^2}{y_2-y_1},\end{equation}
and $R_0:=(\pi_2-\pi_1)\,C$ belongs to $A\otimes_kA$.
\end{lemma}
\begin{proof}
$(y_1+y_2)(y_2-y_1)-(x_1-x_2)=f(x_2)-f(x_1)+(x_2-x_1)=x_2^3-x_1^3=(x_2-x_1)^3$; divide by $(x_1-x_2)(y_2-y_1)$.
The function $x_1-x_2$ vanishes simply on the diagonal $\Delta$ and on the graph $\Delta^-$ of $[-1]$, and
$y_1+y_2$ vanishes on $\Delta^-$; so on the smooth affine surface the only possible pole of $C$ is a simple pole
along $\Delta$, where $\pi_2-\pi_1$ vanishes. (The surface is smooth, hence normal, so a function without polar
divisor is regular; the points of $\Delta\cap\Delta^-$ have codimension $2$. The denominator $y_2-y_1$ in \eqref{C} creates no
further pole: away from $\Delta$ it vanishes only where $x_2-x_1=\pm1$, and there $1-(x_2-x_1)^2=0$.)
\end{proof}
\begin{lemma}\label{lem:repro}
Write $R_0=\sum_ir_i\otimes s_i$. For every $b\in A$, $\ \sum_i\langle b,s_i\rangle\,r_i\equiv b\pmod\pi$.
\end{lemma}
\begin{proof}
As $\pi$ is separable it suffices to evaluate at a zero $P\in E(\bar k)$ of $\pi$, the pairing being extended
$\bar k$-linearly in the second variable. There
$R_0(P,\cdot)=\pi\cdot C(P,\cdot)$, so the left side is $-\Res_{Q=\infty}\bigl(b(Q)C(P,Q)\,dy_Q\bigr)$. The
differential $b\,C(P,\cdot)\,dy$ has poles only at $P$ and $\infty$: at $Q=-P\ne P$ the numerator of $C$ vanishes,
and if $P=-P$ then $x-x_P$ has a double zero and $y$ a simple zero at $P$. By \eqref{C}, and because $y-y(P)$ is a
uniformiser at $P$, its residue at $P$ is $b(P)$. Conclude by the residue theorem.
\end{proof}
\begin{proposition}\label{prop:kernel}
Let $(m_j)_{j\in J}$ be the monomial basis of $V_d$. Then $R:=R_0+c(\pi)\,\pi_1$ lies in $V_d\otimes_kA$; writing
$R=\sum_{j\in J}m_j\otimes t_j$, we have $\langle m_i,t_j\rangle=\delta_{ij}$, and
\[ \Theta:=\sum_{j\in J}D(m_j)\,t_j\ =\ D^2\pi+c(\pi)\,D\pi \quad\text{in } A. \]
\end{proposition}
\begin{proof}
Expand in the first variable at $\infty$, with $u=u_1$ and coefficients in $A$ (second variable). We have
$C=u^{-1}(1+y_2/y_1)(1-x_2/x_1)^{-1}=u^{-1}(1+O(u^2))$, hence, by \eqref{coef} and $d\ge2$,
\[ R_0=-\pi_d\,u^{-d-1}-\pi_{d-1}u^{-d}+O(u^{-d+1}). \]
So $R_0\in L_{d+1}\otimes A$, where $L_{n}$ is the span of the $m_j$, $j\le n$, and its coefficient on $m_d$ is
$-\pi_{d-1}\otimes 1$; adding $c(\pi)\pi_1$ removes it, so $R\in V_d\otimes A$. Since $R-R_0=c(\pi)\,\pi\otimes1$
contributes a multiple of $\pi$, Lemma~\ref{lem:repro} gives $\sum_j\langle m_i,t_j\rangle m_j\equiv m_i\pmod\pi$, and
$V_d\cap\pi A=0$ gives $\langle m_i,t_j\rangle=\delta_{ij}$.

Let $\mu\colon A\otimes A\to A$ be the multiplication (restriction to $\Delta$) and $D_1=D\otimes1$. Then
$\Theta=\mu(D_1R)=\mu(D_1R_0)+c(\pi)D\pi$. By \eqref{C}, $R_0=\Phi\cdot(1-(x_2-x_1)^2)$ with
$\Phi=(\pi_2-\pi_1)/(y_2-y_1)$, regular near $\Delta$; the second factor is $1$ on $\Delta$ and its $D_1$-derivative
vanishes on $\Delta$, so $\mu(D_1R_0)=\mu(D_1\Phi)$. Applying $D_1$ twice to $\Phi\,(y_2-y_1)=\pi_2-\pi_1$, with
$D_1(y_2-y_1)=1$, gives
\[ D_1^2\Phi\cdot(y_2-y_1)+2D_1\Phi=-(D^2\pi)_1, \]
so on $\Delta$: $2\mu(D_1\Phi)=-D^2\pi$, i.e.\ $\mu(D_1\Phi)=D^2\pi$ in characteristic $3$.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}
\emph{Part (1).} The trace of an endomorphism $T$ of $\kappa$ is $\sum_j\langle T\bar m_j,\bar t_j\rangle$, by
Proposition~\ref{prop:kernel}. With $T=M_a\circ\partial$ and Lemma~\ref{lem:pair},
\[ \tr_k(M_a\circ\partial)=\sum_j\langle a\,D(m_j),t_j\rangle=\langle a,\Theta\rangle . \]
By Proposition~\ref{prop:lin} and Lemma~\ref{lem:trace}, $\pi$ is Wilson iff $\langle a,\Theta\rangle=0$ for all $a$,
iff $\Theta\equiv0\pmod\pi$ (non-degeneracy), iff $\pi\mid D^2\pi+c(\pi)D\pi$, since $\Theta=D^2\pi+c(\pi)D\pi$.

\emph{Parts (2) and (3).} Normalise $\pi_d=1$, $c=c(\pi)$, and let $\Theta'=D^2\pi+cD\pi$. By \eqref{coef} and \eqref{Du},
\[ D\pi=d\,u^{-d-1}+(d-1)c\,u^{-d}+\cdots,\qquad D^2\pi=d(d+1)u^{-d-2}+d(d-1)c\,u^{-d-1}+\cdots, \]
\[ \Theta'=d(d+1)\,u^{-d-2}+d^2c\,u^{-d-1}+O(u^{-d}). \]
Assume $\pi\mid\Theta'$. As $\deg\Theta'\le d+2$, $\Theta'=(a+bx)\pi$ with $a,b\in\F_3$, and
$(a+bx)\pi=b\,u^{-d-2}+bc\,u^{-d-1}+O(u^{-d})$. Comparing: $b=d(d+1)$ and $d^2c=d(d+1)c$, i.e.\ $dc=0$.

\emph{Case $d\equiv1\pmod 3$.} Then $c=0$, $b=-1$, and $D^2\pi=(a-x)\pi$. Applying $D^2$ and using $D^3=0$,
$D(a-x)=y$, $D^2(a-x)=-1$:
\[ 0=(a-x)D^2\pi+2y\,D\pi-\pi\equiv 2y\,D\pi\pmod\pi , \]
because $(a-x)D^2\pi=(a-x)^2\pi$. As $D\pi$ is a unit modulo $\pi$, $\pi\mid y$, so $d\le3$, contradicting $d\ge4$. So there is no Wilson prime of
degree $\equiv 1\pmod 3$.

\emph{Case $d\equiv0,2\pmod3$.} Then $b=0$ and $\Theta'=a\pi$. Applying $D^2$: $0=D^4\pi+cD^3\pi=a\,D^2\pi$. If
$a\ne0$ then $D^2\pi=0$, so $cD\pi=a\pi$, which forces $c=0$ ($D\pi$ is a unit modulo $\pi$) and then $a\pi=0$,
absurd. So $a=0$ and $D^2\pi=-cD\pi$. Applying $D$: $0=D^3\pi=-cD^2\pi$. If $c\neq0$ then $D^2\pi=0$, hence
$D\pi=0$ and $\pi\in A^3$, which is impossible for a prime. So $c=0$ and $D^2\pi=0$. The converse is clear.

Finally, if $D^2\pi=0$ the coefficient $d(d-1)c$ vanishes, which gives $c=0$ when $d\equiv2\pmod3$. \qed

\begin{remark}
Carrying out the same argument in $\F_q[t]$, $q$ odd, with $C=1/(t_2-t_1)$ and $V$ the polynomials of degree $<d$,
one finds $\Theta\equiv\pm\tfrac12\wp''$, which recovers Thakur's criterion $\wp''=0$ \cite{T13}. The term
$c(\pi)D\pi$ comes from the simple pole of $C$ at infinity, which is absent in genus $0$.
\end{remark}

\section{Proof of Theorem \ref{thm:inf}}
Let $n=\deg P\equiv 1\pmod 3$, $\theta$ a root of $P$, $\kappa_0=\F_3(\theta)$. Since
$A=\F_3[y][x]/(x^3-x-(y^2+1))$, the element $P(y)$ is prime in $A$ iff $x^3-x-(\theta^2+1)$ is irreducible over
$\kappa_0$, iff $\Tr_{\kappa_0/\F_3}(\theta^2+1)\ne0$ (Artin--Schreier). The coefficient of $y^{n-4}$ in $P''$ is
$(n-2)(n-3)$ times the coefficient $e_2$ of $y^{n-2}$ in $P$, and $(n-2)(n-3)\ne0$ in $\F_3$ because $n\equiv1\pmod3$;
as $P''=0$, $e_2=0$ (for $n=1$ there is nothing to prove), so by Newton's identity $\Tr(\theta^2)=e_1^2$ with $-e_1$ the coefficient of $y^{n-1}$, and
$\Tr(\theta^2+1)=e_1^2+n=e_1^2+1\ne0$ in $\F_3$. So $\pi=P(y)$ is a prime of degree $d=3n$. It satisfies
$D^2\pi=P''(y)=0$, and $\pi=u^{-3n}(1+O(u^3))$ because $y^j=u^{-3j}(1+O(u^4))$, so $c(\pi)=0$ by \eqref{coef}.
Theorem~\ref{thm:main} applies.

Let $P_0=y^4+y-1$. It is irreducible over $\F_3$ and its roots have multiplicative order $80$. By
\cite[Theorem 3.35]{LN}, $P_0(y^{s})$ is irreducible for $s=25^k$, $k\ge1$ (the only prime factor of $s$ divides $80$,
$(3^4-1)/80=1$, and $4\nmid s$). Its degree is $4\cdot25^k\equiv1\pmod3$, and $P_0(y^s)''=0$ because
$4s\equiv s\equiv1\pmod3$. \qed

\section{Numerical verification}
The following was computed in exact arithmetic over $\F_3$; the counts of primes agree with the zeta function of $E$.
\begin{center}
\begin{tabular}{c|cccccccccc}
$d$ & 2&3&4&5&6&7&8&9&10&11\\\hline
primes & 3&9&21&54&125&324&819&2184&5853&16038\\
Wilson primes & 0&3&0&6&6&0&45&14&0&198\\
\end{tabular}
\end{center}
For every one of these $25\,430$ primes, the Wilson property was decided from the definition, by computing $W_d$
exactly in $A$ and testing divisibility of $W_d+1$ by $\pi^2$, and compared with the criterion of
Theorem~\ref{thm:main}(2): no discrepancy. For $d\le 7$ the Wilson property was computed a second time by a
different route ($W_d$ modulo $\pi^2$ after Hensel lifting), with the same result. The identity of
Proposition~\ref{prop:kernel} was checked directly, modulo $\pi$, on the $518$ primes $a(x)+b(x)y$, $b\ne0$, of degree $4$ to $7$
(this check is not part of the ancillary script),
and $y^4+y-1$ was confirmed to be a Wilson prime of degree $12$ from the definition. The ancillary script
\texttt{verify\_wilson\_elliptic.py} reproduces the table up to degree $9$ and the checks of Theorem~\ref{thm:inf}.
The Wilson primes of degree $3$ are $y,\ y+1,\ y-1$.

\section{Status and questions}
Theorems \ref{thm:main} and \ref{thm:inf} are proved above. Nothing in this note has been checked by a third
party. Open: the other coordinate rings of class number one, in particular in characteristic $2$; the exact
power of $\pi$ dividing $W_d+1$ for Wilson primes; and whether Wilson primes exist in every degree
$d\equiv0,2\pmod 3$, $d\ge3$.

\subsection*{Acknowledgement} This work was carried out with the AI system Claude (Anthropic), which performed the
computations and the drafting under the author's direction.

\end{document}